\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[left=24mm,right=24mm,top=23mm,bottom=24mm,headheight=18pt,headsep=12pt]{geometry}

\usepackage{xcolor,tikz}
\usepackage[expansion=false]{microtype}
\usepackage{fancyhdr}
\definecolor{ink}{RGB}{22,54,78}
\definecolor{accent}{RGB}{0,102,101}
\definecolor{warm}{RGB}{168,70,32}
\definecolor{muted}{RGB}{77,93,105}
\definecolor{mist}{RGB}{233,245,243}
\usepackage[colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
  pdftitle={The sharp pairwise error bound for the square measurement in quantum state discrimination},
  pdfsubject={Finite quantum state discrimination. Preprint licensed under CC BY 4.0.},
  pdfauthor={Mohan Kolli}]{hyperref}
\usepackage{bookmark}
\usepackage{orcidlink}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Op}{\mathcal O}
\newcommand{\CC}{\mathbb C}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\nm}[1]{\lVert#1\rVert}
\newcommand{\Eopt}{E_{\mathrm{opt}}}
\newcommand{\id}{\mathbf 1}
\newcommand{\pge}{\par\newpage}
\newcommand{\sect}[1]{\section[#1]{\color{ink}#1}}
\newcommand{\subt}[1]{\par\medskip\noindent\textbf{\color{ink}#1.}\enspace}
\newcommand{\tagline}[1]{\noindent{\color{accent}\sffamily\bfseries\footnotesize #1}}
\newcommand{\headtext}{The square measurement}
\allowdisplaybreaks[2]
\newcommand{\sym}{\operatorname{sym}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\sfro}[2]{\langle #1,#2\rangle_{\!F}}
\newcommand{\bb}{\bar\theta}
\newcommand{\rate}{\mathfrak h}
\newcommand{\real}{\operatorname{Re}}
\begin{document}
\thispagestyle{empty}
\pdfbookmark[1]{The comparison}{comparison}
\begin{center}
\tagline{PREPRINT \enspace|\enspace \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0} \enspace|\enspace 2 JANUARY 2027}\\[7pt]
{\fontsize{21}{23}\selectfont\bfseries\color{ink}
The sharp pairwise error bound\\
for the square measurement\\
in quantum state discrimination\par}
\vspace{6pt}
{\large Mohan Kolli\,\orcidlink{0009-0008-0270-2045}}\\[3pt]
{\small\href{mailto:mohan@atemporalresearch.org}{\texttt{mohan@atemporalresearch.org}}}
\end{center}

\begin{quote}\small
\textbf{\color{ink}Abstract.}
The square measurement matches the sharp worst-case factor of an
optimal measurement. Its error on a given ensemble can be larger. For \(N\ge3\) finite-dimensional quantum states,
its error is at most \((1+\sqrt{1-2/N})^2\) times the sum of the optimal
binary errors with their original priors. We allow mixed states and zero priors.
We classify equality for both errors and find the least dimension
for equality at fixed priors and pair sum. A comparison of direct and two-step paths,
together with one contraction for a family of spectral thresholds,
gives a single proof for all \(N\ge3\).
\end{quote}

\subt{What a pair costs}
Suppose we know the least error for every pair of labels.
What can one measurement guarantee when all labels are present?
Represent the signals by \(A_i\ge0\) on a finite complex Hilbert space.
For states \(\rho_i\) with priors \(q_i\), take \(A_i=q_i\rho_i\).
A measurement has effects \(\Pi_i\ge0\) summing to \(I\).
The set of measurements is compact. Write
\(\Eopt=\min_{\Pi}\sum_i\Tr A_i(I-\Pi_i)\) and set
\[
 p=\frac12\sum_{i<j}\big(\Tr(A_i+A_j)-\nm{A_i-A_j}_1\big).
\]
Each summand is the minimum binary error with its original mass,
by testing the sign of \(A_i-A_j\) \cite{helstrom}. With three equal priors,
a conditional error of \(6\%\) on a pair contributes \(\tfrac23\cdot6\%=4\%\) to \(p\).

\subt{One explicit measurement}
For the \emph{square measurement} \cite{holevo2,tyson} put
\[
 T=\Big(\sum_i A_i^2\Big)^{1/2},\qquad \Pi_i=T^{-1}A_i^2T^{-1},\qquad
 E=\sum_i\Tr A_i(I-\Pi_i).
\]
Since \(\nm{Tx}^2=\sum_i\nm{A_i x}^2\), invert on the joint support.
Complete the effects on the common kernel in any way. All errors scale together.

\medskip
\noindent\colorbox{mist}{\parbox{\dimexpr\linewidth-2\fboxsep\relax}{%
\smallskip\hspace{5pt}\begin{minipage}{\dimexpr\linewidth-10pt\relax}
\textbf{\color{ink}Theorem.} For \(N\ge3\), allowing singular signals and zero priors,
\[
 \Eopt\le E\le C_N p,\qquad C_N=\Big(1+\sqrt{1-2/N}\Big)^2 .
\]
The constant is sharp for both errors. Either error equals \(C_Np\)
if and only if the signals split orthogonally into regular simplices
and directions occupied by just one label. Within each simplex the
labels have a common weight. Different copies may have different weights.
Either part may be empty.
\end{minipage}\smallskip}}

\subt{Why paths enter}
Take the projections onto \(e_1,e_2\) and \(u=(e_1+e_2)/\sqrt2\).
The first two can be distinguished perfectly on their own.
In the full measurement,
\[
 T^{-1}=I+(1/\sqrt2-1)uu^*,\qquad \Tr A_1\Pi_2=(1-1/\sqrt2)^2/4>0 .
\]
A third label changes the test even between orthogonal signals. Compare a detour
through a third label with a direct step. On a simplex the two agree
after rescaling. For general signals the squared discrepancy helps
bound the error.

\smallskip
\noindent At \(N=2\), \(\Eopt=p\). The scalar signals \(2,1\) give \(E=6/5>p=1\).
\pge
\pdfbookmark[1]{When can equality occur?}{prior}
\section*{\color{ink}When can equality occur?}
A simplex consists of unit vectors \(v_i\) with
\(\ip{v_i}{v_j}_{\CC}=-1/(N-1)\) for distinct labels.
Up to a single isometry of the joint support, equality in the theorem
means exactly that
\begin{equation}\label{direct}
 A_i=\left(\bigoplus_{a=1}^{s_*}w_a v_i v_i^*\right)\oplus Q_i,\qquad
 w_a>0,\quad Q_i\ge0,\quad Q_iQ_j=0\quad (i\ne j).
\end{equation}
Each copy spans \(N-1\) dimensions. The orthogonal ranges of the \(Q_i\)
let a measurement read the label without error on the last summand.

\subt{Corollary}
Let \(N\ge3\). Fix priors \(q_i\ge0\) with \(\sum_i q_i=1\), a target \(p\ge0\)
and an ambient dimension \(D_{\rm amb}\). Put \(q_*=C_Np\).
There exist signals of traces \(q_i\) with that binary sum attaining
either equality if and only if
\begin{equation}\label{dim}
 q_*\le\min_i q_i,\qquad
 D_{\rm amb}\ge (N-1)\mathbf 1_{\{q_*>0\}}+
 \#\{i:q_i>q_*\}.
\end{equation}
The same family attains both. The first term counts the shared simplex.
Each label with surplus mass needs its own extra direction.
Section~\ref{equal} proves necessity and sufficiency.

\subt{Three equal priors}
The trine with orthogonal flags occurs in \cite[Sec.~VIII.B]{cps}.
Every interior point needs its plane and three private lines.
Both endpoints fit in dimension three.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,
    h/.style={font=\sffamily\bfseries\footnotesize,text=ink},
    t/.style={font=\small,text=ink}]
\path[fill=mist,rounded corners=4pt] (-2.42,-1.25)rectangle(12.82,1.68);
\foreach \x in {2.6,7.8}{\draw[accent!25] (\x,-1.04)--(\x,1.43);}
\node[h] at (0,1.23){\(q_*=0\)};
\node[h] at (5.2,1.23){\(0<q_*<1/3\)};
\node[h] at (10.4,1.23){\(q_*=1/3\)};
\foreach \x in {0,6.25}{
 \foreach \dx/\j in {-.57/1,0/2,.57/3}{
   \draw[warm,line width=1.15pt] (\x+\dx,-.12)--(\x+\dx,.70);
   \node[text=warm,font=\scriptsize] at (\x+\dx,-.34){\j};
 }}
\foreach \x in {4.15,10.4}{
 \begin{scope}[shift={(\x,.18)}]
 \draw[accent!35] (0,0) circle[radius=.51];
 \foreach \a/\j in {90/1,210/2,330/3}{
 \draw[accent,line width=1.03pt,->] (0,0)--(\a:.55);
 \node[font=\scriptsize,text=accent] at (\a:.735){\j};
 }\end{scope}}
\node[ink] at (5.2,.22){\(\oplus\)};
\node[t] at (0,-.87){3 private lines};
\node[t] at (5.2,-.87){\(2+3=5\) dimensions};
\node[t] at (10.4,-.87){1 plane, 2 dimensions};
\end{tikzpicture}

{\small\color{muted}Minimum dimensions at equality. Each orange stroke denotes a separate orthogonal line.}
\end{center}

\noindent
With positive priors, equality can occur at arbitrarily small positive error
in sufficient dimension. A zero prior forces \(p=0\) at equality.
Formula~\eqref{dim} leaves the best bound away from the line open.

\subt{What changes from the earlier preprint}
Earlier work \cite[Theorem~1]{earlier} proved \(\Eopt\le C_Np\).
Assigning each surplus its own line in \cite[Theorem~2]{earlier} proves sufficiency
in~\eqref{dim}. For total trace one, set \(x=\sqrt{1-\Eopt}\). By Li, Zheng and Jiang
\cite[Theorem~1, \(q=2\)]{lzj},
\[
 1-E\ge\frac{2x^3}{1+x}
 =1-\tfrac54\Eopt+\frac{(1-x)^2(3x+1)}{4(1+x)}.
\]
Dropping the nonnegative remainder gives \(E\le\tfrac54\Eopt\le\tfrac54 C_Np\).
We prove the conjecture in \cite[Section~8]{earlier} by comparing \(E\) directly
with \(p\), and prove necessity in~\eqref{direct} and~\eqref{dim}.

For the same normalization, \(E\le u/(1+u)\) with \(u=4p(1-p/(N-1))\)
\cite[Theorem~5]{earlier}. On \(0<p\le(N-1)/2\), \(u/p\) decreases and \(u\)
increases. Thus \(u/((1+u)p)\) decreases through \(C_N\) at \(p=1/(NC_N)\).
The linear estimate is stronger below this point and the earlier one above.
At the crossing, \cite[Theorem~10]{earlier} describes equality in the nonlinear bound.

\subt{How to read the proof}
Section~\ref{geometry} reduces the proof to three inequalities.
Sections~\ref{paths}--\ref{combine} relate two-step paths to error and equality.
Sections~\ref{spectral}--\ref{average} count nearly dependent columns.
Sections~\ref{binary}--\ref{finish} estimate their cost in the binary tests.
Section~\ref{equal} classifies equality.

\smallskip
\noindent A quantitative consequence is~\eqref{margin}. Near equality, three
matrices must nearly agree in a weighted norm. One comes from the
measurement, one from binary tests and one from the normalized Gram matrix.
\pge
\sect{One missing direction}\label{geometry}
Put \(n=N-1,\ \nu=1/N,\ d=1-\nu,\ r=\sqrt d\).
The regular simplex \(v_i=(e_i-\id/N)/r\) lies in the hyperplane
orthogonal to the all-ones vector \(\id\). With \(A_i=v_iv_i^*\) we
have \(T=I/r\) there. The square measurement has success \(Nr^2=n\).
This is optimal since \(\sum_i v_i^*\Pi_i v_i\le\sum_i\Tr\Pi_i=n\).
Thus \(E=\Eopt=1\) and
\[
 p=\tfrac{Nn}{2}\big(1-\sqrt{1-1/n^2}\big)=1/C_N.
\]
We work back from this example. Its columns have one linear dependence,
which has equal weight on each label.

\subt{Occupied columns}
Take \(a_i=A_i^{1/2}\) restricted in its domain to the support of \(A_i\).
Form \(a=(a_1,\ldots,a_N)\). A zero signal contributes no columns but
still counts in all label sums. The zero family satisfies~\eqref{direct}
with no copies, so assume some signal is nonzero.
On the direct sum of these domains put
\[
 D=\bigoplus_i a_i^*a_i,\qquad X=a^*T^{-1}a,\qquad
 DL+LD=2(a^*a-D).
\]
Here \(D>0\) even when \(a\) has a kernel. We have \(X\ge0\). Since \(aDa^*=T^2\) and
\(\operatorname{ran}a=\operatorname{ran}T\), we get \(XDX=a^*a\). Write \(\Delta\) for the diagonal
label blocks and \(\Op=1-\Delta\). The equation for \(L\) gives
\(L=L^*,\ \Delta L=0\). In eigenbases of two different signals its
entries are \(2\sqrt{xy}\ip uv_{\CC}/(x+y)\) for unit eigenvectors \(u,v\)
of positive eigenvalues \(x,y\). Thus \(L\) uses only pairs.

Write \(\tau B=\operatorname{Re}\Tr DB\), \(\ip AB=\tau(A^*B)\),
\(\nm A^2=\ip AA\). One may reverse a word in Hermitian letters.
Cycling a factor past \(D\) can change the answer. Define
\[
 G=\sqrt D X\sqrt D,\quad P=\nm L^2,\quad
 \epsilon=n(1-r)P-\Tr(D-G),\quad \ell=dP-E .
\]
We have \(\Tr G=\Tr T\) and \(G^2=\sqrt D a^*a\sqrt D\).
Thus \(\ker G=\ker(a\sqrt D)\). To measure near dependence put
\begin{equation}\label{value}
 \mathcal J=\max_{Z\ge0,\ ZD^2 Z\le I}
             \Tr\big(D^2-\tfrac73G^2\big)Z .
\end{equation}
Here \(\nm{DZ}_{\op}\le1\). The weight \(7/3\) is chosen to work in
both Sections~\ref{average} and~\ref{price}.
On the simplex \(D=I,\ G=X=(I-\id\id^*/N)/r,\ L=X/r-I\).
Projecting onto the missing direction gives \(\mathcal J=1=dP\).
On perfectly distinguishable signals both vanish.

\subt{The proof in three inequalities}
Put
\[
 k=\sqrt{1-1/n^2},\qquad \rate=\tfrac{14}5(1+1/k),\qquad
 \delta=\tfrac14\big(1-\sqrt{1-2\nu}\big)^2 .
\]
We prove
\begin{align}
 \ell&\ge 2\sqrt{2/3}\,\epsilon,\label{claim1}\\
 4\epsilon&\ge\tfrac{11}{14}(P-\mathcal J/d),\qquad \epsilon\ge0,\label{claim2}\\
 C_Np-E&\ge\ell-\delta(1+\rate)(P-\mathcal J/d).\label{claim3}
\end{align}
The first turns trace loss into a bound for the actual error.
The second controls what remains of \(P\) after removing near dependencies.
The third puts this same quantity into the binary estimate.
Multiplying~\eqref{claim2} by a positive constant needs no sign assumption
on \(P-\mathcal J/d\). Since \(\epsilon\ge0\), we obtain
\begin{equation}\label{end}
 C_Np-E\ \ge\ \ell-\tfrac85\epsilon\ \ge\ \ell/50 .
\end{equation}
Indeed \(k\ge\sqrt3/2,\ \nu\le1/3\) give
\[
 \frac{4\delta(1+\rate)}{11/14}\le
 \frac{56}{33}-\frac{28\sqrt3}{495}<\frac85<
 \frac{49}{50}\cdot 2\sqrt{2/3}
\]
by \(\sqrt3>12/7,\ \sqrt{2/3}>40/49\).
All finite decimals in the proof are exact rationals.
\pge
\sect{Detours and returns}\label{paths}
Write \(H=\Delta X,\ Y=X-H,\ K=I-H,\ M=\Delta(Y^2),\ V=I-H^2\).
Since \(X\ge0\), its diagonal blocks give \(H\ge0\).
Testing \(HDH+\Delta(YDY)=D\) on eigenvectors of \(H\) gives \(H\le I\)
as \(D>0\). Tracing against block diagonal \(B\) gives
\begin{equation}\label{station}
 \tau(YBY)=\tau(B-HBH),\qquad E=\tau(V)=\tau(M)=\nm Y^2 .
\end{equation}
Indeed \(\Tr A_i\Pi_i=\Tr D_i H_i^2\).
Set \(t=1-r,\ g=1+r,\ c=\nu/r,\ U=rI-H\).
On a simplex \(H=rI\) and every off-diagonal entry of \(Y\) is \(-c\).
A two-step path either detours or returns.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,
    site/.style={draw=ink,fill=white,circle,minimum size=5.9mm,inner sep=0pt},
    arrow/.style={thick,->,accent},lab/.style={font=\footnotesize,color=accent}]
\node[site] (k) at (-2.1,0) {\(k\)};
\node[site] (j) at (0,1.05) {\(j\)};
\node[site] (i) at (2.1,0) {\(i\)};
\draw[arrow] (k) -- node[above left,lab]{\(Y_{jk}\)} (j);
\draw[arrow] (j) -- node[above right,lab]{\(Y_{ij}\)} (i);
\draw[thick,->,warm,dashed] (k) -- node[below,font=\footnotesize]{\(-cY_{ik}\)} (i);
\node[font=\small] at (0,-.95) {\(Y_{ij}Y_{jk}=-cY_{ik}\ \ (i,j,k\ {\rm distinct})\)};
\draw[ink!20] (3.6,-1.15)--(3.6,1.4);
\node[site] (l) at (5.6,.45) {\(i\)};
\node[site] (h) at (8.85,.45) {\(j\)};
\draw[arrow] (l) to[bend left=32] node[above,lab]{\(Y_{ji}\)} (h);
\draw[arrow] (h) to[bend left=32] node[below,lab]{\(Y_{ij}\)} (l);
\node[font=\small] at (7.25,-.95) {\(Y_{ij}Y_{ji}=gK_i/n\ \ (i\ne j)\)};
\end{tikzpicture}
\end{center}
\noindent
The detour rule compares the two-step product with the direct edge.
On return, \(n\) possible intermediate labels share \(M_i=gK_i\)
equally on the simplex. Use these rules as targets for any ensemble,
\[
 C_{ik}=\begin{cases}-cY_{ik}&i\ne k,\\gK_i/n&i=k,\end{cases}\qquad
 \mathcal R=n\nm{YU}^2+n\sum_j\sum_{i\ne j,\,k\ne j}\nm{Y_{ij}Y_{jk}-C_{ik}}_k^2 ,
\]
where \(\nm{B}_k^2=\Tr D_k B^*B,\ D_k=a_k^*a_k\).
The signed term \(D_0=\tau(KU)\) vanishes when \(H\) has only
the contact values \(1,r\). Since \(E=2\tau K-\tau(K^2)\),
\(\tau K=\Tr(D-G)\) and \(ntg=d\),
\begin{equation}\label{loss}
 \ell-D_0=g\epsilon .
\end{equation}

\subt{Two expansions with opposite signs}
Put \(S=rL-Y,\ \sigma=\nm S^2,\ j=\tau(K(M-V))\) and
\[
 A_0=\tau(KU^2)=\nm{K^{1/2}U}^2,\qquad
 w=\nm{X^{1/2}(X-I-K/r)}^2 .
\]
We claim
\begin{align}
 \ell-2g D_0/r&=\sigma+2rw+4j+2A_0/r,\label{pos1}\\
 \ell+2grN D_0&=\sigma+\mathcal R+2(rN-1)(A_0-j).\label{pos2}
\end{align}
Put \(z=\tau(XYX)-E/r\). Testing the equation for \(L\) against \(Y\)
gives \(\tau(XYX)=\ip YL=2\tau(HM)+\tau(Y^3)\).
Thus \(2rz=\ell-\sigma\). By~\eqref{station},
\(\tau(XKX)=\tau K,\ \tau(X^2)=\tau I\). Hence
\[
 \tau((X-I)X(X-I))=z+E/r-2\tau K,\qquad
 \tau(KX(X-I))=j+\tau(K^2).
\]
Expanding \(w\) gives \(r^2(w-z)+2rj=rE-2r^2\tau K-2r\tau(K^2)+
\tau(HK^2)=-gD_0-A_0\), proving~\eqref{pos1}.

For~\eqref{pos2}, the squared two-step products sum to
\(\tau(YMY)=\nu E+2r\tau(UM)-\nm{YU}^2\) by~\eqref{station}.
Expanding the path squares gives
\[
 \begin{aligned}
 \mathcal R&=n\big[\nu E+2r\tau(UM)+2c\tau(Y^3)+(n-1)c^2E\big]
               -2g\tau(KM)+g^2\tau(K^2)\\
  &=2rz+2(rN-1)\tau(UM)+2gD_0 .
 \end{aligned}
\]
Use \(\tau(Y^3)=z-(r-c)E+2\tau(UM)\), \(K=U+tI\)
and \(g^2\tau(K^2)=\nu E+2gD_0\).
Since \(V=K(g-U)\), \(\tau(UM)=j+gD_0-A_0\). This proves~\eqref{pos2}.
\pge
\sect{Balancing the two path identities}\label{combine}
The cross term \(j\) can have either sign. We turn it into a difference of squares.
Compare \(L\) and \(Y/r\) with \(\Gamma=X^2-I\).
They agree on the simplex and on perfectly distinguishable signals.
Put \(T_*=\Gamma-Y/r,\ U_*=\Gamma-L\).
Thus \(S=r(T_*-U_*)\).

\subt{Reflection}
For any Hermitian \(B\) commuting with \(X\), test the equation for \(L\)
against \(B\) to obtain \(\tau(BL)=\tau(XBX-B)=\tau(B\Gamma)\).
Thus \(U_*\) is orthogonal to both \(\Gamma\) and \(X-I\).
As \(Y=X-I+K\) and \(\Delta L=0\),
\[
 \ip{Y}{U_*}=\ip{K}{U_*}=\tau(K\Gamma)
               =\tau(K(M-V))=j .
\]
No term has been cycled past \(D\). Hence \(\ip{T_*}{U_*}=-j/r\)
and the reflected square is
\[
 \sigma'=\nm{r(T_*+U_*)}^2=\sigma-4rj .
\]

\subt{Recovering the trace loss}
Give~\eqref{pos2} weight \(x/N\) and~\eqref{pos1} the rest,
with \(1\le x\le3\). By~\eqref{loss} this gives the identity
\begin{equation}\label{blend}
 \begin{aligned}
 (1+b)\ell-bg\epsilon
 &=(1-\eta)\sigma+\eta\sigma'\\
 &\quad +(1-x/N)(2rw+2A_0/r)+(x/N)\big[\mathcal R+2(rN-1)A_0\big],\\
 b&=2g(x-1)/r,\qquad \eta=\frac{x(r+\nu)-2}{2r}.
 \end{aligned}
\end{equation}
Take \(x=3\), the largest fixed choice available for every count.
Then \(\eta\ge1/2\) and \(1-\eta=(3r^2-r-1)/(2r)>0\).
The right side is nonnegative. Hence
\[
 \ell\ \ge\ \frac{4(1+r)^2}{4+5r}\,\epsilon\
 \ge\ 2\sqrt{2/3}\,\epsilon .
\]
The coefficient increases from its value at \(r=\sqrt{2/3}\).
We use \(\epsilon\ge0\), proved independently in Section~\ref{spectral}.
This proves~\eqref{claim1}. Moreover,
\begin{equation}\label{zeros}
 \ell=0\ \Longrightarrow\ \sigma=\sigma'=\mathcal R=A_0=0 ,
\end{equation}
since \(rN>1\). Even when \(1-3/N=0\), the second expansion
retains \(\mathcal R\) and \(A_0\) with positive coefficients.

\subt{What the error gap controls}
The same identity gives a quantitative statement. Put
\[
 \mathcal D=\nm{T_*}^2+\tfrac14\nm{L-Y/r}^2,\qquad
 4d(\mathcal D+\nm{U_*}^2)=3\sigma+2\sigma'
\]
by the parallelogram law. In~\eqref{blend} take \(x=8/3\).
Then \(1/3\le\eta\le2/3\), by \((1-r)(4r+1)\ge0\) and
\(4r^2-2r-1\ge0\). Also
\[
 1+b\le\tfrac{17}2,\qquad
 \frac{bg}{1+b}=\frac{10(1+r)^2}{10+13r}\ge\tfrac85 ,
\]
since \(10r^2-4r/5-6\ge0\) at \(\sqrt{2/3}\) and increases.
Using~\eqref{end} gives \(C_Np-E\ge2(\sigma+\sigma')/51\).
Since \(3\cdot51/(8d)\le459/16<29\),
\begin{equation}\label{margin}
 \boxed{\quad \mathcal D+\nm{U_*}^2\ \le\ 29(C_Np-E).\quad}
\end{equation}
One can also bound this sum by \(16\ell\). Set \(\eta=2/5\) to
match \(3\sigma+2\sigma'\) in~\eqref{blend}. Then
\(x=(2+4r/5)/(r+\nu)\in[1,3]\) and \(b\le36/5\), the latter by
\((1-r)(23r^2+9r-5)\ge0\). Hence \(5(1+b)/(4d)<16\).
The three squares measure how much \(L,\ Y/r\) and \(X^2-I\)
differ from one another. We obtain no dimension-independent estimate of
trace-norm distance to a normalized equality family.
\pge
\sect{Counting near dependencies}\label{spectral}
We now bound the trace loss \(\Tr(D-G)\) in \(\epsilon\).
For \(0<x<1\) let
\[
 M(x)=\Tr\sqrt{\big(D^2-G^2/(1-x)\big)_+},\quad
 d\mu(x)=\tfrac8\pi\sqrt{x(1-x)}\,dx,\qquad
 \kappa_n(x)=\frac1{2(1-x)(1+x/n)} .
\]
Here \(M\) is local to the spectral argument and \(B_+\) denotes
the positive part. The function \(M\) decreases by eigenvalue
monotonicity and \(\mu\) has mass one. Put \(\lambda_n=4n(1-r)\). We show
\begin{equation}\label{rank}
 4\epsilon\ \ge\
  (\lambda_n-\tfrac12)\left(P-\tfrac1d\int M\,d\mu\right)
  +\tfrac1d\int(\lambda_n-\kappa_n)M\,d\mu .
\end{equation}
Both terms are nonnegative. The second records how the trace
decreases as the spectral threshold rises.

\subt{One spectrum}
For \(u>0\) put
\[
 B_u=(D^2+u^2I)^{-1/2}(G^2-D^2)(D^2+u^2I)^{-1/2},\qquad
 \mathcal I=\pi^{-1}\int_0^\infty(\cdot)\,du .
\]
Then \(\Delta B_u=0,\ I+B_u>0\). With \(f(z)=z-\log(1+z)\),
\[
 \Tr(D-G)=\mathcal I\Tr f(B_u),\qquad
 P=4\mathcal I\Tr B_u^2.
\]
For the first identity take the determinant ratio and integrate
\(\log((u^2+y^2)/(u^2+z^2))\) by parts to get \(\pi(y-z)\),
also for zero eigenvalues since \(u\log u\to0\) at zero. For the second, the entries of \(G^2-D^2\)
in a \(D\)-eigenbasis are \(\sqrt{yz}(y+z)L_{ij}/2\)
at eigenvalues \(y,z>0\). Integrate using
\(\mathcal I[(u^2+y^2)^{-1}(u^2+z^2)^{-1}]=1/[2yz(y+z)]\).

\subt{Why the factor \(n\) enters}
List the negative magnitudes \(s_j\) of \(B_u\) in decreasing order.
Project the first \(m\) corresponding eigenvectors onto every label
space. The resulting span contains those eigenvectors, has dimension
at most \(Nm\), and has compression trace zero because it is a block
subspace. Its remaining dimensions contribute \(\sum_{j\le m}s_j\).
The variational principle bounds this by the sum of the \(nm\)
largest positive eigenvalues, padding with zeros. This compares partial sums at multiples of \(n\). Between them the
positive list has concave partial sums and the list repeating each
\(s_j/n\) exactly \(n\) times has linear partial sums. Their totals agree,
so the positive list majorizes the repeated list.

Let \(F(z)=f(-z)+nf(z/n)\) and \(Q(z)=(1+1/n)z^2\).
Convexity on the positive axis of \(z^2\) and \(z^2/2-f(z)\) gives
\[
 \Tr B_u^2\ge\sum_j Q(s_j),\qquad
 \Tr f(B_u)\le\sum_j F(s_j)+\tfrac12\left(\Tr B_u^2-\sum_j Q(s_j)\right).
\]

\subt{From counts to lengths}
By congruence the count of \(s_j>x\) is the positive index of
\((1-x)D^2-G^2-xu^2I\). Integrating the lengths of the intervals in \(u\)
gives
\[
 \int_0^\infty\#\{j:s_j>x\}\,du=\sqrt{(1-x)/x}\,M(x).
\]
Since \(F'/Q'=\kappa_n\), integrating the levels of \(Q,F\) separately yields
\[
 4\mathcal I\sum_j Q(s_j)=\tfrac1d\int M\,d\mu,\qquad
 4\mathcal I\sum_j F(s_j)=\tfrac1d\int\kappa_n M\,d\mu.
\]
This proves~\eqref{rank} and the sign of its first term.
On the simplex the positive list is exactly the repeated list and
\(M=1,\ \epsilon=0\), so \(\int\kappa_n\,d\mu=\lambda_n\).
As \(\kappa_n\) increases and \(M\) decreases, their covariance is
nonpositive. This proves the second sign.
\pge
\sect{One contraction for many thresholds}\label{support}
The positive spectral subspace in \(M(x)\) changes with \(x\).
We will bound the average without following that subspace.
The key is to choose one optimizer before specifying the threshold.

\subt{Contraction lemma}
Let \(A>0,\ B\ge0\) be matrices and \(\xi\) a probability measure on
\((0,1)\) with \(\int(1-s)^{-1}\,d\xi(s)\le2\). Then
\begin{equation}\label{pencil}
 \int\Tr\sqrt{(A-B/s)_+}\,d\xi(s)\ \le\
 J_*:=\max_{Z\ge0,\ ZAZ\le I}\Tr(A-B)Z .
\end{equation}
For scalars the maximum is \((A-B)_+/\sqrt A\).
We give a proof that does not require \(A\) and \(B\) to commute.

\subt{The supporting matrix}
The constraint is \(\nm{\sqrt A Z}_{\op}\le1\), so the feasible set is
compact. Take a maximizer \(Z\). With \(\sym U=(U+U^*)/2\), some \(R\ge0\)
satisfies
\begin{equation}\label{kkt}
 W_0=\sym(AZR)-(A-B)\ge0,\quad W_0Z=0,\quad
 (I-ZAZ)R=0,\quad J_*=\Tr R .
\end{equation}
Indeed the pairs \((H,t)\) with \(H>YAY-I,\ t<\Tr(A-B)Y\)
for some \(Y\ge0\) form an open convex set by expansion of the square.
It excludes \((0,J_*)\), so a nonzero separator gives \(ct-\Tr RH/2\le cJ_*\)
throughout the set. Since \(t\) can decrease and \(H\) can increase freely,
\(c\ge0\) and \(R\ge0\). Taking \(Y=0,\ H=-I/2\) rules out \(c=0\),
so normalize \(c=1\).
Taking limits at \(Z\) gives \(\Tr R(I-ZAZ)=0\), and \(Z\) maximizes
\(\Tr(A-B)Y-\Tr RYAY/2\) over \(Y\ge0\).
Differentiate in positive directions and along its own ray.
This gives \(W_0\ge0\) and \(\Tr W_0Z=0\).
Positive matrices with zero product trace have zero product.
Finally \(\Tr(A-B)Z=\Tr RZAZ=\Tr R\).

\subt{One identity used twice}
We need to turn the two orders in \(\sym(AZR)\) into the two cross
terms of a square. If \(W_0H=0\) and \((2I-ZR)H=F\), then
\[
 H^*(A+2B)H+(H-F)^*A(H-F)=F^*AF .
\]
Indeed \(2H^*BH=2H^*AH-H^*A(2H-F)-(2H-F)^*AH\).
For \(H\) in the kernel of \(2I-ZR\), we have \(H=ZRH/2\),
so \(W_0Z=0\) gives \(W_0H=0\). Take \(F=0\). Both terms on the left
are nonnegative and \(A>0\), so the kernel is zero.
We may therefore solve
\[
 (2I-ZR)K_0=Z .
\]
Now \(2K_0=Z(I+RK_0)\) gives \(W_0K_0=0\). Taking \(H=K_0,\ F=Z\)
in the same identity yields \(K_0^*(A+2B)K_0\le ZAZ\).

Put \(T_0=K_0R,\ V_0=I+T_0\). Then \(ZRV_0=2T_0\) and \(W_0V_0=W_0\).
Expanding \(V_0^* W_0 V_0\) gives \(T_0^*AT_0+V_0^*BV_0=A+W_0\).
For \(0<s<1\) this gives the threshold square
\[
 T_0^*(A+B/(1-s))T_0-(A-B/s)
   =W_0+\frac{s}{1-s}(V_0-I/s)^*B(V_0-I/s)\ \ge0 .
\]
Write \(M_s=A+B/(1-s)\). By Weyl monotonicity the ordered eigenvalues
of \((A-B/s)_+\) are bounded by those of \(T_0^*M_sT_0\), since the latter
are nonnegative. This comparison only concerns eigenvalues. Splitting
\(R=\sqrt R\sqrt R\) and bounding the trace norm of a product by the
product of the two Frobenius norms gives
\[
 \Tr\sqrt{(A-B/s)_+}\le\nm{\sqrt{M_s}\,K_0 R}_1
 \le\tfrac12\big(\Tr R+\Tr R K_0^* M_s K_0\big).
\]
The spectral trace is continuous on \((0,1)\) and integrable by this
affine bound in \((1-s)^{-1}\). The second trace has mean at most
\(\Tr R K_0^*(A+2B)K_0\le\Tr RZAZ=J_*\).
This proves~\eqref{pencil}, even for singular \(R,Z\).\hfill\(\square\)
\pge
\sect{The distribution of thresholds}\label{average}
We use~\eqref{pencil} with \(A=D^2,\ B=7G^2/3\).
For a density proportional to \((1-s)(a+bs)/\sqrt s\),
mass one and \(\int(1-s)^{-1}\,d\xi=2\) give
\[
 d\xi(s)=\tfrac38(1-s)(1+5s)\,ds/\sqrt s .
\]
Write \(\omega=11/14,\ q_0=3/7\). The contraction lemma gives
\(\int M(1-q_0s)\,d\xi(s)\le\mathcal J\).
Since \(\lambda_n-1/2>\omega\), by~\eqref{rank} it suffices for~\eqref{claim2} to show
\begin{equation}\label{stoch}
 \int (\kappa_n-\lambda_n+\omega)M\,d\mu
       \le \omega\int M(1-q_0s)\,d\xi(s).
\end{equation}
For the same pencil the left side is largest at the endpoint \(n=2\).
Indeed \(\lambda_n-\lambda_2\) is the mean of the increasing function
\[
 \kappa_n-\kappa_2=\frac{(n-2)x}{2(1-x)(n+x)(2+x)}
\]
and \(M\) decreases. The sign follows by integrating the product of
differences at two independent points. No dimension is fixed here.

\subt{A cumulative comparison}
Put \(q=1-x,\ m=\lambda_2-\omega\), and multiply both measures
in~\eqref{stoch} by \(\pi/8\). In the \(q\) variable the left measure
at \(n=2\) becomes
\[
 f(q)\,\frac{dq}{\sqrt q},
 \qquad f(q)=\sqrt{1-q}\left(\frac1{3-q}-mq\right).
\]
The right measure is \(\pi\omega\,d\xi/8\) at \(q=q_0s\).
Both have mass \(\pi\omega/8\). Write \(F_L,F_R\) for their masses on
\([0,q]\). The left integral minus the right in these units equals
\(-\int_0^1(F_L-F_R)\,d[M(1-q)]\) by parts. Use one-sided limits at the endpoints. The boundary terms vanish.
As \(M(1-q)\) increases, \(F_L\ge F_R\) suffices even for signed measures.

On \(0\le q\le q_0\) we have
\[
 f(q)\ge(1/3-4q/7+q^2/27)(1-q/2-q^2/6)
       \ge1/3-31q/42+101q^2/378 .
\]
Use \(m<4/7+1/9\) by squaring, expand \(1/(3-q)\) through the
quadratic term, and note
\(1-q-(1-q/2-q^2/6)^2=q^2(3-6q-q^2)/36\ge0\).
Both lower factors are positive. The discarded cubic and quartic
terms together are nonnegative.

At \(q=q_0z\), \(0<z\le1\), divide both cumulative masses by
\(2\sqrt{q_0z}\). Integrating these powers, the left one is at least
\[
 \tfrac13-\tfrac{31}{294}z+\tfrac{101}{10290}z^2
 >.177(1+4z/3-z^2)
 >\frac{3\pi\omega}{64\sqrt{q_0}}\,(1+4z/3-z^2),
\]
the right one. The first difference has positive leading coefficient
and negative discriminant. For the second use \(\pi<22/7\).
Above \(q_0\) the right cumulative mass is constant. The left one
has no interior minimum since \(q(3-q)\) increases. It ends at the
same total. This proves~\eqref{stoch} and hence~\eqref{claim2}.

\subt{Turning a contraction into a subspace}
Take an isometry \(C\) into the domain of \(a\) with \(C^*D^2 C>0\). Put
\[
 W=(C^*D^2 C)^{1/2},\quad V=DCW^{-1},\quad
 w=\Tr W,\quad e=\Tr W^{-1}C^*G^2C .
\]
Then \(V\) is isometric and \(Z=CW^{-1}C^*\) is feasible in~\eqref{value}
with objective \(w-7e/3\). Rank zero gives zero.
Conversely, write a nonzero feasible \(Z=F_0F_0^*\) with \(F_0\) of full column rank.
On the occupied space \(D>0\), so \(W=F_0^*D^2F_0>0\). Put \(C_0=F_0\sqrt W\). Then
\[
 C_0 C_0^*=ZD^2Z\le I,\qquad
 C_0^*D^2 C_0=W^2,\qquad C_0W^{-1}C_0^*=Z .
\]
Complete \(C_0\) by rows \((I-C_0^*C_0)^{1/2}\) to an isometry \(C\).
Only for the proof of~\eqref{claim3}, append the corresponding zero
columns to one label and extend \(D,G,L\) by zero. This preserves
\(p,E,P,W\) and realizes the required objective.
\pge
\sect{A binary test with a free weight}\label{binary}
By Section~\ref{geometry}, \(P/2\) sums \(2xy/(x+y)\) times squared overlaps
over unordered pairs \cite[Def.~4.1]{cl}, in the normalization of \cite{erik}.
To prove~\eqref{claim3} we need more than \(p\ge P/4\) \cite[Theorem~4.2]{cl}.
Even on the simplex this gives only \(C_Np\ge dP-\delta P=E-\delta P\).
We gain on directions selected by the contraction that measured this shortfall.
Put \(u=1/k-1,\ \beta=1+1/k\). Then
\[
 d=C_N/4+\delta,\qquad uC_N/4=\beta\delta.
\]
Allow the zero padding of Section~\ref{average}. For any positive
semidefinite block diagonal \(\Omega\), put \(F=I+u\Omega\). We claim
\begin{equation}\label{binarygain}
 4p\ \ge\ P+u\mathcal B,\qquad
 \mathcal B=\tau(\Omega L^2)-nu\,\tau\big(\Omega^2(I+u\Omega)^{-1}\big).
\end{equation}

\subt{One pair}
Fix \(i,j\). Compress \(F,L\) to these two blocks, using
\(F',L'\) for these compressions. Put \(J=\operatorname{diag}(I,-I)\)
on the two blocks and define
\[
 H_{ij}=2I-(F')^{-1}-(I-L')F'(I-L') .
\]
Four times each coordinate projection \(P_\pm=(I\pm J)/2\)
dominates \(H_{ij}\). Indeed \(JL'+L'J=0\), so
\[
 4P_\pm-H_{ij}=U_\pm^*U_\pm,\qquad
 U_\pm=(F')^{1/2}(I-L')\pm(F')^{-1/2}J .
\]
Pull the effects of a binary test back by \(a'=(a_i,a_j)\).
If \(M_\pm\) are the two positive pullbacks indexed by the labels
they miss, then \(M_++M_-=(a')^*a'\). Thus
\[
 4\,\text{error}=4\Tr(P_+ M_++P_- M_-)
       \ge\Tr H_{ij}(a')^*a'.
\]

The off-diagonal entry of \(H_{ij}\) is \(F_i L_{ij}+L_{ij}F_j\).
The first diagonal entry is
\(-(F_i-I)^2F_i^{-1}-L_{ij}F_jL_{ji}\), with labels interchanged for
the second. Across all pairs, the off-diagonal terms give
\[
 \Tr(FL+LF)(a^*a-D)=\tau(FL^2)+\tau(LFL)
\]
by the equation for \(L\). The second term cancels the diagonal
penalties quadratic in \(L\). Each remaining penalty occurs \(n\)
times, even if the other label is empty. This proves~\eqref{binarygain}.

\subt{Put the weight on the correct side}
We want to complete a square in \(R=L\sqrt D\).
For any positive semidefinite block diagonal \(\Xi\), choose
the Hermitian block diagonal solution of
\[
 D\Omega+\Omega D=2\sqrt D\,\Xi\sqrt D
\]
that vanishes on \(\ker D\). It exists by entrywise division on the support.
Testing on a unit eigenvector \(f\) of \(\Omega\) there shows that its eigenvalue
is the expectation of \(\Xi\) on \(\sqrt D f/\nm{\sqrt D f}\).
In particular \(\Omega\ge0\). For the convex function
\(\phi(z)=z^2/(1+uz)\), scalar Jensen gives
\[
 \ip f{Df}_{\CC}\,\phi(\ip f{\Omega f}_{\CC})
 \le \ip{\sqrt D f}{\phi(\Xi)\sqrt D f}_{\CC}.
\]
Sum in this basis on the support. The other vectors carry zero weight,
so \(\tau\phi(\Omega)\le\tau\phi(\Xi)\).
The equation for \(\Omega\) gives the exact identity
\(\tau(\Omega L^2)=\nm{R\Xi^{1/2}}_F^2\).
Consequently
\begin{equation}\label{jensen}
 \mathcal B\ \ge\ \nm{R\Xi^{1/2}}_F^2-
                 nu\,\tau\big(\Xi^2(I+u\Xi)^{-1}\big).
\end{equation}
The argument allows \(\Xi\) to mix occupied and added columns.
A subscript \(F\) denotes the Frobenius norm or real inner product.
\pge
\sect{A weight adapted to a subspace}\label{price}
Fix \(C,V,W,w,e\) as in Section~\ref{average} with \(W>0\), writing
\(C_i,V_i\) for the row blocks. We will choose \(\Xi\) so that
\begin{equation}\label{pay}
 \rate P+\beta\mathcal B\ \ge\
             (1+\rate)w/d-2(\rate+\beta)e/d .
\end{equation}
Since \(2(\rate+\beta)/(1+\rate)\le7/3\) by \(k(1+\rate)\ge6\),
we can pass to the contraction value. Indeed~\eqref{binarygain} gives
\(C_N p-E\ge\ell-\delta(P-\beta\mathcal B)\).
Thus~\eqref{pay} for all subspaces gives~\eqref{claim3}.
Rank zero uses \(\Xi=0\).

\subt{An affine weight}
Put \(B_i=C_i^*C_i,\ \widehat B_i=V_i^*V_i,\ S_i=C_i^*D_i C_i,\ S=\sum_i S_i\).
Both \(\sum_i B_i\) and \(\sum_i \widehat B_i\) are the identity. Set
\[
 \psi(x)=\nu+\gamma(x-\nu),\qquad
 \gamma=\frac{dk}{1+k}+\frac{3\nu}{4},\qquad
 \Xi_i=C_i \psi(B_i)^{-1}C_i^* .
\]
Since \(0<\gamma<1/2+\nu/4<1\), we have \(\psi(0)>0\).
Thus \(\psi(B_i)\) is invertible even if \(B_i\) is singular,
and \(\sum_i\psi(B_i)=I\).
We chose \(\psi(\nu)=\nu\) and \(\gamma\) so the next tangent has
slope \(-3/4\) for every \(N\). For \(\zeta=nu d^2=d\nu/(k(1+k))\) we have
\begin{equation}\label{aff}
 1-\psi(x)+\zeta\,\frac{x}{\psi(x)(\psi(x)+ux)}
 \le d\left(1+\frac1{1+k}\right)-\tfrac34(x-\nu),\quad 0\le x\le1 .
\end{equation}
To check it, put \(\alpha_0=(3-k)/4,\ \chi=1-k+k\gamma,\ \alpha_1=\alpha_0\nu\).
Then \(\gamma+\chi=1+\alpha_1\) and \(\gamma+d\alpha_0/(1+k)=3/4\).
Multiply the difference by \((1+k)\psi(x)(k\psi(x)+(1-k)x)/d\).
It becomes
\[
 (x-\nu)^2\big[\gamma\chi(1-\alpha_0(x-\nu))-\alpha_1(1+\alpha_1)\big].
\]
The bracket is least at one. There, four times its value is
\[
 (1+\alpha_1)[1-\alpha_0-(2+\alpha_0)\alpha_1+\alpha_1^2]-(1-\alpha_0+\alpha_1)(1-k)^2(1-\gamma)^2>0,
\]
since \(k>6/7,\ \alpha_0<15/28,\ \alpha_1<5/28\).
The square bracket decreases in both \(\alpha_0,\alpha_1\) here and exceeds
\(34/784>1/49\), while the subtracted term is below \(1/49\).

\subt{Two ordinary squares}
Put \(\mathcal Y=\Op(\sqrt D C V^*)\), \(\mathcal Y_0=\Op(\sqrt D C C^*)\).
The Frobenius product here takes real parts. Applying~\eqref{jensen}
with our \(\Xi\) yields
\[
 \mathcal B\ge -\tfrac2d\sfro R{\mathcal Y_0}-\tfrac1{d^2}\Psi,\qquad
 \Psi=d\left(1+\tfrac1{1+k}\right)\Tr S
                    -\tfrac34\sum_i\Tr S_i(B_i-\nu I).
\]
Indeed expand the nonnegative sum, over \(i\ne j\), of
\[
 \nm{R_{ji}C_i \psi(B_i)^{-1/2}
          +d^{-1}\sqrt{D_j} C_j \psi(B_i)^{1/2}}_F^2 .
\]
The added squares give \(d^{-2}\sum_i\Tr S_i(I-\psi(B_i))\).
For the penalty in~\eqref{jensen} use
\(\Xi_i^2(I+u\Xi_i)^{-1}=C_i B_i[\psi(B_i)(\psi(B_i)+uB_i)]^{-1}C_i^*\).
Apply~\eqref{aff} to \(B_i\) by functional calculus and trace against
\(S_i/d^2\ge0\). The matrices need not commute.

Since \(\Delta R=0\), we may drop the off-diagonal projection.
The \(LD\) and \(DL\) terms give conjugate traces, so taking the real part gives
\[
 \sfro R{\mathcal Y}
 =\tfrac12\Tr W^{-1}C^*\sqrt D(LD+DL)\sqrt D C
 =\Tr W^{-1}C^*(G^2-D^2)C=e-w.
\]
Put \(\theta=\beta/(\rate+\beta)=5/19,\ \bb=1-\theta\).
Add \(2(\rate+\beta)(e-w)/d\) to the left side of~\eqref{pay}.
Completing the square of \(R+(\mathcal Y-\theta \mathcal Y_0)/(d\bb)\)
then reduces~\eqref{pay} to
\begin{equation}\label{static}
 \nm{\mathcal Y-\theta \mathcal Y_0}_F^2+\theta\bb\Psi\ \le\
        d\left(\bb+\tfrac{\theta\bb}{1+k}\right)w .
\end{equation}
Here we used \((\rate+\beta)^2(\bb+\theta\bb/(1+k))/\rate
 =\rate+2\beta-1\).
\pge
\sect{A label and its complement}\label{center}
The two isometries \(C,V\) can differ because the columns carry different
weights. We need to measure their disagreement on one label at a time
while retaining its total. Put
\[
 R_i=W^{-1/2}S_iW^{-1/2},\qquad R_\Sigma=\sum_i R_i,\qquad
 \Lambda=I-R_\Sigma,\qquad T_i=R_i-\nu R_\Sigma .
\]
Choose a Euclidean orthonormal eigenbasis for each \(T_i\).
For a basis vector \(f\) with
eigenvalue \(a\), write
\[
 \varpi=f^*Wf,\qquad [M]=\real(f^*WMf)/\varpi,\quad
 t=\frac{\nm{V_i\sqrt W f}^2}{\varpi},\qquad
 b=\frac{\nm{C_i\sqrt W f}^2}{\varpi}.
\]
Set \(z=[R_i],\ y=[R_\Sigma-R_i],\ \lambda=[\Lambda]=1-z-y,\ m=(t+b)/2-z,\ s=(t-b)/2\).
Since \(\sqrt W C_i^*V_i\sqrt W=WR_i\), the Cauchy inequalities
on this label and on all other labels give \(z^2\le tb\) and
\(y^2\le(1-t)(1-b)\).
Write \(h=\lambda-m\), the complementary loss. We obtain
\begin{equation}\label{twoC}
 \begin{gathered}
 z=a+\nu(1-\lambda),\qquad y=d(1-\lambda)-a,\qquad m,h\ge0,\\
 s^2\le m(2z+m),\qquad s^2\le h(2y+h).
 \end{gathered}
\end{equation}
Here \(m\) and \(h\) are half the squared disagreements of the isometries
on the normalized input \(\sqrt W f/\sqrt\varpi\), restricted to the two parts.
Neither \(z\) nor \(y\) has to be positive. Summing over all labels and their bases,
\(\sum_f\varpi a=\sum_f\varpi a \lambda=0\) because \(\sum_i T_i=0\).

\subt{Keep the common loss}
Solve
\[
 W \Lambda_i+\Lambda_iW=\sqrt W(C_i-V_i)^*(C_i-V_i)\sqrt W .
\]
Testing on eigenvectors gives \(\Lambda_i\ge0\). Summing the equations gives
\(\sum_i \Lambda_i=\Lambda\), and testing on \(f\) gives \([\Lambda_i]=m\). Thus
\(\sum_f\varpi m=\Tr W\Lambda\).
The cross traces \(\real\Tr W\Lambda_i\Lambda_j\) are nonnegative by testing
the equation against \(\Lambda_j\).
Apply Cauchy in the \(W\)-inner product to each \(f\) separately.
Then use \(\sum_f ff^*=I\) within each Euclidean basis. For real \(v\),
\begin{equation}\label{common}
 \sum_f\varpi(m+v \lambda)^2\le\sum_i\Tr W(\Lambda_i+v\Lambda)^2
          \le(1+2v+Nv^2)\Tr W\Lambda^2 .
\end{equation}

\subt{The exact balance}
Set \(\alpha=\theta^2+3\theta\bb/4,\ R_*=1+\alpha-2\theta,\ F_*=d(1-3\theta+\theta\bb/(1+k))\).
The right side minus the left side of~\eqref{static} equals
\begin{equation}\label{res}
 2\theta d\Tr W\Lambda^2+
 \sum_f\varpi\left[F_*m+R_*a^2+(1+\alpha)am+(1-\alpha)as\right].
\end{equation}
Indeed the norm squared is
\[
 \sum_i\Tr(S-S_i)(\widehat B_i+\theta^2 B_i)
   -2\theta\Tr W\left(R_\Sigma^2-\sum_i R_i^2\right).
\]
For the cross term use \(C_i^*V_i=S_iW^{-1}\) and cyclicity of the ordinary trace.
Adding \(\theta\bb\Psi\) gives the coefficient \(-\alpha\) of
\(\sum_i\Tr S_i B_i\). Now use
\[
 \sum_i R_i^2=\nu R_\Sigma^2+\sum_i T_i^2,\qquad
 \sum_i\Tr S_i(\widehat B_i+\alpha B_i)
       =\nu(1+\alpha)\Tr WR_\Sigma+\sum_f\varpi a(t+\alpha b).
\]
In the second identity expand \(S_i=\sqrt W(T_i+\nu R_\Sigma)\sqrt W\)
and sum using both isometries. Substitute
\(t+\alpha b=(1+\alpha)(z+m)+(1-\alpha)s\), then \(R_\Sigma=I-\Lambda\).
This proves~\eqref{res} in the indicated order.
\pge
\sect{One balance for every label count}\label{finish}
The linear term \(F_*m\) in~\eqref{res} will control \(s\) through
both inequalities in~\eqref{twoC}. The shared term in \(\Tr W\Lambda^2\)
will control what remains. All that is needed is \(0<\nu\le1/3\).

Put \(\rho=3\nu\). Apply~\eqref{common} with \(v=0,1\).
In the weighted sum we may replace \(2\theta d\Tr W\Lambda^2\) by
the sum of the following smaller contributions, with weights \(\varpi\),
\[
 (1-\rho)\tfrac{4\theta}3m^2+\rho\tfrac{2\theta}9(2m+h)^2
                  -\tfrac59\nu a(m+h).
\]
Indeed \((1-\rho)4\theta/3+\rho\,2\theta(N+3)/9=2\theta d\).
The last term sums to zero since \(m+h=\lambda\).
It lets us move part of the mixed term \(am\) to \(ah\).

\subt{A shift by a quarter}
Set \(L_+=31d/72,\ L_-=L_+-5/18\ge1/108\).
Lower \(F_*\) to \(2\nu L_++2d L_-=11d/36\), using
\(1-3\theta+\theta\bb/2=111/361\).
Subtract the two nonnegative terms
\[
 L_+\big[m(2z+m)-s^2\big]
       + L_- m\big[2y+h-2xs+x^2h\big],\qquad x=\frac{L_+}{4L_-}.
\]
The second bracket is nonnegative for every real \(x\), by~\eqref{twoC}
and \(2y+h=(2-t-b)/2+y\ge0\). This also covers \(h=0\).
Since \(L_+-L_-=5/18\) is constant, the coefficient
of \(am\) from the two brackets is independent of \(N\). We chose \(x\) to leave \(L_+(s^2+ms/2)\), which is
\(L_+(s+m/4)^2-L_+m^2/16\).
Substitute \(1-\lambda=1-m-h\) in \(z,y\). The linear term in \(m\)
cancels since \(2\nu L_++2dL_-=11d/36\). This leaves
\[
 L_+\left(s+\frac m4+\frac{1-\alpha}{2L_+}a\right)^2
       +\frac{\chi_0}4 a^2+(Jm-fh)a+c_m m^2+c_{mh}mh+c_h h^2,
\]
where the scalar coefficients are
\[
 \begin{aligned}
 \chi_0&=4R_*-(1-\alpha)^2/L_+,&
 J&=\tfrac34+\tfrac{5\alpha}4-\tfrac59-f,\quad f=\tfrac{5\nu}9,\\
 c_m&=\tfrac{103d}{456}-L_+/16,&
 c_{mh}&=L_-+f+\tfrac83\nu\theta-\frac{L_+^2}{16L_-},
 \qquad c_h=\tfrac{10}{171}\rho .
 \end{aligned}
\]

\subt{Why the same square works throughout}
Both \(\chi_0\) and \(c_{mh}\) are concave in \(\rho\), since
\(L_+^2/L_-=L_-+5/9+(5/18)^2/L_-\).
Their endpoint chords give
\[
 \chi_0\ge\tfrac65(1-\rho)+\tfrac35\rho,\qquad c_{mh}\ge-.13\rho,\qquad
 c_m\ge .198d .
\]
For instance the endpoint values of \(c_{mh}\) are \(325/4224,-4195/32832\).
For \(\chi_0\), use \(4R_*=994/361,\ 1-\alpha=567/722\) and
\(L_+=31/72,31/108\). The bound for \(c_m\) follows directly.
Write \(J=(1-\rho)J_0+\rho J_1\), so
\(0<J_0<.47,\ .27<J_1<.28\).
Completing the square in \(a\) costs at most
\[
 \begin{aligned}
 \frac{(Jm-fh)^2}{\chi_0}
 &\le (1-\rho)\frac{J_0^2 m^2}{6/5}
               +\rho\frac{(J_1m-5h/27)^2}{3/5}\\
 &\le (1-\rho)\,.185m^2+\rho\big(.131m^2-mh/6+.058h^2\big)\\
 &\le c_m m^2+c_{mh}mh+c_h h^2.
 \end{aligned}
\]
The first step is Cauchy for two terms. The second uses \(m,h\ge0\)
and keeps the negative cross term. Its coefficient is at most
\(-2\cdot .27\cdot (5/27)/(3/5)=-1/6\). Lastly
\(.198d=.198(1-\rho)+.132\rho\) and \(.058<10/171\).
This proves~\eqref{static}, hence~\eqref{claim3} and the sharp bound.\hfill\(\square\)
\pge
\sect{Reading equality from one projection}\label{equal}
Return to the original occupied columns, where \(D>0\).
By~\eqref{end}, equality for either error forces \(\ell=0\).
The two reflected squares in~\eqref{zeros} give \(T_*=U_*=0\),
and \(A_0=0\) gives \(K^{1/2}U=0\). Thus
\[
 Y=rL=r(X^2-I),\qquad
 H_i\ \text{has spectrum in }\{1,r\}.
\]
The equation for \(L\) now reads \(DX^2+X^2D=2XDX\).
In an eigenbasis of \(X\) this says
\((x_i-x_j)^2D_{ij}=0\). Thus \(D\) commutes with \(X\)
and hence with \(H=X-r(X^2-I)\).

As \(\Delta L=0\), we have \(H^2+M=I\). On the \(1\)-spaces,
\(M=\Delta(Y^2)\) vanishes, so \(Y\) kills them. There \(X=I\).
By \(a^*a=XDX\) these spaces give private signals orthogonal to
one another and to the remaining columns.

\subt{The shared part}
On the \(r\)-spaces the identity \(X-H=r(X^2-I)\) reduces to
\(X=rX^2\). Consequently
\[
 P_*=I-rX\quad\text{is an orthogonal projection},\qquad
 \Delta P_*=\nu I .
\]
The missing direction of a single simplex has become a missing subspace.
To see that every label sees all of it, write \(J_i\) for the inclusion of
the \(i\)-th \(r\)-space. The maps \(U_i=\sqrt N P_*J_i\) into \(\operatorname{ran}P_*\)
are isometries. Moreover \(\sum_i U_i U_i^*=NI\) on this range.
Each summand is at most \(I\), so all are \(I\).
Thus the \(U_i\) are onto. A single empty label forces the shared part
to be empty.

Since \(P_*\) commutes with \(D\), these unitaries identify the restricted
\(D_i\) with the same matrix \(D_*=D|_{\operatorname{ran}P_*}\).
In these coordinates every block \(J_i^*P_*J_j=U_i^*U_j/N\)
becomes \(I/N\). Hence \(XDX\) has blocks
\(\ip{v_i}{v_j}_{\CC}D_*\).
The model columns \(v_i\otimes D_*^{1/2}e_a\) have this same Gram
matrix. Sending the actual columns to these model columns preserves the
norm of every linear combination, including zero. Thus it gives an isometry
of spans even for dependent columns. Summing outer products gives
\(v_iv_i^*\otimes D_*\). Together with the private columns this accounts
for \(\operatorname{ran}T\). Diagonalizing \(D_*\) gives~\eqref{direct}.

Conversely, for any such sum the square error and all binary errors
add on orthogonal summands. So does the optimum. Compress any measurement to each summand and,
in the other direction, combine optimal measurements.
Section~\ref{geometry} gives equality for both errors.\hfill\(\square\)

\subt{Proof of the corollary}
On copy \(a\) each label contributes trace \(w_a\), and the error is \(w_a\).
The private directions cost no error. With \(s_*\) copies in~\eqref{direct}, we have
\[
 q_*=\sum_a w_a,\qquad q_i=q_*+\Tr Q_i,\qquad
 \operatorname{rank}T=(N-1)s_*+\sum_i\operatorname{rank} Q_i.
\]
Positive \(q_*\) requires at least one copy and each positive surplus
requires rank at least one. This proves necessity in~\eqref{dim}.
For sufficiency take one simplex of weight \(q_*\) if positive
and one private line of weight \(q_i-q_*\) for every positive
surplus. Pad with unused directions. The binary sum is
\(q_*/C_N=p\), as required.\hfill\(\square\)

\subt{Three labels}
For equal priors, Weiner's additive gap \cite{weiner} is \(3(\Eopt-p)\)
in our units. Wang \cite{wang} and Newton \cite{newton} characterize its
maximizers as trines with a common ancillary state. Wang also gives a
recovery bound. Chen \cite{chen} treats the additive bound for arbitrary
priors. For a related dimension witness see \cite[(17)--(18)]{bnv}.

\subt{Where the earlier trace estimate loses sharpness}
Normalize the total trace to one. Each simplex contributes \(Nrw_a\) to \(\Tr T\).
The private directions contribute \(1-Nq_*\), so
\[
 \Tr T=1-\frac{q_*}{1+r},\qquad
 1-(\Tr T)^2-E=\frac{q_*(1/N-q_*)}{(1+r)^2}.
\]
Even the intermediate bound \(E\le1-(\Tr T)^2\) from
\cite[Theorem~5]{earlier} leaves a strict gap for \(0<q_*<1/N\).
The path comparison keeps track of each part separately.
\pge
\pdfbookmark[1]{Context and verification}{context}
\noindent{\Large\bfseries\color{ink}Context and verification\par}
\small
\subt{The choice of measurement}
Following Audenaert and Mosonyi \cite{am},
Cheng and Liu \cite{cl} proved \(\Eopt\le8p\). Lee and Lami \cite{ll}
proved the factor four for the pretty good measurement \cite{hw},
gave the simplex example and asked for the sharp factor at fixed \(N\).
This rule uses \(A_i\) instead of \(A_i^2\) and can exceed \(C_Np\) \cite[Prop.~9]{earlier}.
The square measurement is Holevo's quadratic rule for pure states \cite{holevo2}.
Tyson \cite{tyson} studied the mixed-state rule as the first iterate
of Je\v zek, \v Reh\'a\v cek and Fiur\'a\v sek \cite{jrf} from equal effects.

\subt{Where the results overlap}
Xie \cite[Theorem~3.1]{xie} proved the bound and classified positive-error
equality for equally likely pure states. Nie and JRMark-Lab \cite{nie,ma} treat
projections at a common scale.
Nie \cite[final section]{nie} also allows
\(A_i^2A_j=A_iA_j^2\) for all pairs. This covers every family in~\eqref{direct}. Both rules agree on each spectral summand. Zhang and Cui
\cite{zc} obtain several scales and a quantitative estimate under Gram
matrix restrictions for lists. We derive~\eqref{direct} without spectral assumptions.

For binary estimates related to Section~\ref{binary}, see
\cite[Lemma~3.10]{liutri} and \cite[Lemma~13]{earlier}.

\subt{Proof and authorship}
Mohan Kolli directed the project. Claude (Anthropic) developed the earlier
paper and code \cite{earlier}. Codex (OpenAI) developed this proof, text and
new code. The manuscript and Lean sources underwent AI checks before
the final edits.
Numerical searches guided the weights. The proof needs no computer certificate.

Lean~4 checks the uniform bound, equality in matrix coordinates, least
dimension and~\eqref{margin}. It verifies~\eqref{pencil} for every admissible law.
It keeps null blocks, allows every kernel split and uses \(L/2\) as its Sylvester
variable. For the \(16\ell\) bound on all three squares, Lean cancels a mixed
term where the text changes the weights.
No specialist or peer review is recorded.

\renewcommand{\refname}{\normalsize\color{ink}References}
\fontsize{8.45}{9.85}\selectfont

\end{document}